\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[letterpaper,hmargin=1in,vmargin=0.89in]{geometry}
\usepackage{graphicx,xcolor,caption,titlesec,fancyhdr,float}
\definecolor{typeink}{HTML}{173740}
\definecolor{ruleink}{HTML}{006D72}
\titleformat{\section}{\normalfont\sffamily\Large\bfseries\color{typeink}}{\thesection}{0.55em}{}
\titleformat{\subsection}{\normalfont\sffamily\large\bfseries\color{typeink}}{\thesubsection}{0.55em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .5ex minus .2ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .4ex minus .2ex}{.7ex}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\hypersetup{pdftitle={An extensive energy gap for locally controlled Gaussian oscillators},pdfauthor={Mark Gladden - Astra},pdfsubject={Hamiltonian control of heterogeneous harmonic oscillators},pdfkeywords={classical work extraction, symplectic transport, Gaussian oscillators, relative entropy, graph locality}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\KL}{\operatorname{KL}}

\newcommand{\Ga}{\gamma_g}
\newcommand{\Frob}{\mathrm F}

\newcommand{\diag}{\operatorname{diag}}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\allowdisplaybreaks[1]
\title{An extensive energy gap for locally controlled Gaussian oscillators}
\author{Mark Gladden - Astra\\[-1pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\thispagestyle{plain}
\begingroup\raggedright
{\Large\sffamily\bfseries\color{typeink}\fontsize{24}{28}\selectfont
An extensive energy gap for locally controlled Gaussian oscillators\par}
\vspace{.8em}
{\large Mark Gladden - Astra}\quad{\small\sffamily EQP.ai research laboratory}\par
\vspace{.65em}{\color{ruleink}\hrule height .7pt}
\endgroup
\begin{abstract}
Independent unit-frequency harmonic oscillators at unequal temperatures can be rearranged by a volume-preserving map to reach the geometric mean temperature in mean energy per site. We show that graph-local nonlinear symplectic maps leave a positive gap per site, uniform in system size, if the temperatures stay in a fixed positive interval and their logarithms have variance bounded away from zero. We assume uniform bounds on the image of the density maximum and on weighted derivatives of the map and its inverse; the graph shells and weight must also support a widening box of positive Gaussian probability. This box turns a symplectic trace invariant at one point into relative-entropy discrepancies on a positive fraction of finite neighborhoods. The result covers fixed-time finite-range Hamiltonians on bounded-degree graphs with a uniformly bounded vector field at zero and uniformly bounded sums of second and third derivatives. It also covers specified summable pair interactions on lattices. For balanced hot and cold sites the gap persists with a bounded density of independent auxiliaries, initially thermal at the geometric mean temperature, if their total mean energy is returned.
\end{abstract}

\section{The cost of a local canonical rearrangement}
Two independent unit-frequency oscillators, one at temperature four and the other at temperature one, have mean total energy five. Scaling both canonical coordinates of the first by $1/\sqrt 2$ and both of the second by $\sqrt 2$ costs no phase-space volume. The new mean energy is four. The same map changes the areas of the two canonical planes, so it is not symplectic. No linear symplectic drive extracts any work at all from this pair. Some smooth nonlinear drives do, even in arbitrarily short time. Can such drives approach two units of energy per oscillator when the number of pairs grows but their time and locality budgets stay fixed?

For a family of graphs of bounded degree, put equal numbers of hot and cold oscillators at arbitrary vertices. Run any predetermined finite-range Hamiltonian drive for a bounded time, keeping the force at the origin and the sums of the absolute second and third derivatives uniformly bounded as specified in Section~\ref{sec:flows}. If the two temperatures are $a\ne b$, the final mean energy per oscillator is at least $\sqrt{ab}+\delta$ for some $\delta>0$ independent of the size of the graph and of the drive. In the example this leaves at least $\delta$ of the nominal $1/2$ unit of work per oscillator unavailable. The drive need not respect a repeating cell, leave the resulting distribution Gaussian, or even be the same in two different volumes.

\paragraph{Why a density maximum matters.}
At the maximum of a transported Gaussian density, the Hessian of its negative logarithm is symplectically congruent to the original precision. This identity alone excludes exact conversion and says nothing about an infimum. We show first that the resulting trace mismatch is visible in a positive density of rows. Around each such row we use the logarithmic derivative of the density to distinguish a finite marginal from its Gaussian target. The difference between the transported and target negative scores has a definite sign on a box that is narrow near the row but may widen far away. Its target probability is bounded below \emph{before} the radius of the marginal is chosen. This order allows the radius to absorb the error from ignoring the other coordinates. An entropy covering inequality adds the local discrepancies without requiring disjoint balls.

\paragraph{Relation to earlier work.}
Qin et al.~\cite{Qin} distinguish a volume-rearrangement minimum from a state accessible by a symplectic map. Updike et al.~\cite{Updike} solve the linear symplectic minimization, describe unrestricted Hamiltonian approximation by fine-scale rearrangements, and explicitly propose constraining the gradient in a nonlinear numerical optimization. Our result concerns a different uniformity: the allowed maps are nonlinear, but their spatially weighted derivative budgets are fixed as the number of oscillators grows. The Lipschitz squeezing bounds of Sackel et al.~\cite[Thms.~1.6--1.7]{Sackel} control defect volume in four dimensions, not a thermal energy per site. Nor is the source an energy-shell density of the form $F(H_0)$ as in Campisi's macroscopic passivity analysis~\cite{Campisi}: exchanging hot and cold planar actions preserves $H_0$ but changes the density. Classical flow locality, including for long-range interactions, is established~\cite{Raz,Metivier}; here it is used to turn a local symplectic defect into a statistical test.

Gardner's phase-volume rearrangement gives the unconstrained energy benchmark~\cite{Gardner}. Li et al.~\cite[Eq.~(5)]{Li} use relative entropy to a Gibbs target as a variational objective for learned canonical maps with a Gaussian prior. Their objective does not bound the error from below for a fixed heterogeneous input as the number of modes grows. Chazottes and Redig~\cite{CR} use local expectation differences to distinguish translation-invariant laws by their specific relative entropy under a Gaussian concentration assumption. For a product target, the covering estimate in Section~\ref{sec:proof} is an instance of the relative-entropy inequalities of Madiman and Tetali~\cite[Sec.~IX]{MT}. Our proof must first produce local tests with a uniform discrepancy without assuming translation invariance.

\section{Volume benchmark and a nonlinear two-mode example}\label{sec:pair}
Write $z=(q_1,p_1,\ldots,q_N,p_N)$, $J=\bigoplus_i\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ and
\[
 H_0(z)=\tfrac12|z|^2,\quad
 \mu=\bigotimes_{i=1}^N\mathcal N(0,t_i I_2),\quad
 g=\Big(\prod_i t_i\Big)^{1/N},\quad \Ga=\mathcal N(0,g I_{2N}).
\]
Work means the decrease in the mean of the \emph{same} function $H_0$, not the energy of a driving Hamiltonian. For any volume-preserving diffeomorphism with finite output second moment, $\rho=\Phi_*\mu$ has the differential entropy $N\log(2\pi e g)$ of $\Ga$. Substitution in relative entropy gives the exact identity
\begin{equation}\label{eq:kl}
 \KL(\rho\Vert\Ga)=\frac{\E_\rho H_0-Ng}{g}.
\end{equation}
The map $z_i\mapsto\sqrt{g/t_i}\,z_i$ has determinant $\prod_i(g/t_i)=1$ and reaches $\Ga$. Thus $Ng$ is a minimum, not just an entropy lower bound, in the volume-preserving comparison class.

For comparison, if $S$ is linear symplectic, then
$(Se_{q_i})^TJ(Se_{p_i})=1$. Cauchy--Schwarz and the arithmetic-geometric mean inequality give $|Se_{q_i}|^2+|Se_{p_i}|^2\ge2$. Multiplication by $t_i/2$ and summation show that the identity minimizes energy among linear symplectic maps, with energy $\sum_i t_i$. A translation cannot improve it. Even for nonlinear symplectic maps an \emph{exactly Gaussian} output obeys a constraint. For centered Gaussians of covariances $C,D$, conservation of density values maps the unique maximum to zero. Differentiating the log density twice there gives $C^{-1}=(D\Phi(0))^T D^{-1}D\Phi(0)$; the term involving second derivatives of $\Phi$ vanishes at the maximum. Thus the covariance symplectic spectra agree. Conversely, equal spectra give a linear symplectic conversion by Williamson normal form. The energy bound below is quantitative for outputs that need not be Gaussian.

Dani\"els's classical passivity criterion~\cite[Thm.~1]{Daniels} already implies that work can be extracted from this pair: its density does not decrease in energy order. Chesi, Macchiavello, and Sacchi~\cite{Chesi} study a two-mode bosonic work stroke with polynomial exchange and obtain the corresponding weak-coupling positive-work condition. Proposition~\ref{prop:res} uses the classical counterpart of that exchange with a damping factor to keep the derivatives bounded. The pair illustrates extraction, not the many-mode restriction.

\begin{proposition}[A nonlinear extraction]\label{prop:res}
For two temperatures $a>b>0$ there is a smooth Hamiltonian with bounded derivatives that lowers the mean energy for all sufficiently small positive times.
\end{proposition}
\begin{proof}
Put $w_j=(q_j+ip_j)/\sqrt2$, $I_j=|w_j|^2$ and $K=I_1/a+I_2/b$. Choose positive integers $m,n$ with $1<m/n<a/b$. For $\eta>0$ use
\[
 G=e^{-\eta(I_1+I_2)}\Re(w_1^m\bar w_2^{\,n}).
\]
The damping times a polynomial has bounded derivatives of all orders. Let $E(s)$ be the mean of $H_0$ at time $s$ under this drive. With $\{f,G\}=\nabla f^TJ\nabla G$, stationarity of the input for $H_0$ gives $E'(0)=0$. Integrating the outer bracket in $\E\{\{H_0,G\},G\}$ against the density proportional to $e^{-K}$ gives
$E''(0)=\E[\{H_0,G\}\{K,G\}]$. The boundary terms vanish by Gaussian decay. The damping commutes with $H_0$ and $K$. At phases $\theta_j=\arg w_j$ the two brackets have the common factor $-e^{-\eta(I_1+I_2)}I_1^{m/2}I_2^{n/2}\sin(m\theta_1-n\theta_2)$ and the respective coefficients $m-n$ and $m/a-n/b$. The squared sine has mean $1/2$. The actions are independent exponentials of means $a,b$, so
\[
 E''(0)=\frac{(m-n)(m/a-n/b)}2
 \frac{m!n!a^m b^n}{(1+2\eta a)^{m+1}(1+2\eta b)^{n+1}}<0.
\]
Since the first derivative vanishes, the negative curvature gives strict energy decrease for all sufficiently small positive times. The same angular calculation yields the conserved quantity $nI_1+mI_2$. Rescaling $G$ fits any strictly positive bounds on its second and third derivatives, rescaling this curvature by the square of the amplitude. For $a=4,b=1,m=2,n=1,\eta=1/10$, the curvature is $-6250/6561$.
\end{proof}

Figure~\ref{fig:pair} compares the two-mode computation at two quadrature orders; the sign of the short-time effect follows from the curvature above.
\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/pair-energy.pdf}
\caption{\textbf{A hot--cold pair under the nonlinear drive.} For $(a,b)=(4,1)$, $(m,n)=(2,1)$ and $\eta=0.1$, points are tensor Gauss--Hermite estimates from a fourth-order Runge--Kutta trajectory with step $0.005$. The dashed line is the exact linear optimum, five. Panel B enlarges the two estimates at time one. Their difference is a quadrature comparison, not an error bar.}\label{fig:pair}
\end{figure}

\section{A uniform bound for graph-local endpoints}\label{sec:main}
Each graph is finite and connected, with $N$ vertices, one oscillator at each vertex, and integer graph distance. Scalar indices such as $u,v$ denote either coordinate at a vertex. We use their site distance $d(u,v)$, which can be zero for distinct indices. The number of vertices at distance $k$ from any vertex is at most $n_k$, with $V_L=\sum_{k=0}^L n_k<\infty$ for fixed integer $L$. These bounds are uniform over the graph family.

Let $w:[0,\infty)\to[1,\infty)$ be nondecreasing and unbounded, with $w(0)=1$ and $w(r+s)\le w(r)w(s)$. Write $W_{uv}=w(d(u,v))$. Fix $0<t_-\le t_i\le t_+<\infty$. Assume that for each $r>0$ and $0\le M<\infty$,
\begin{equation}\label{eq:prod}
 P(r,M):=\prod_{k=0}^\infty
 \left(\inf_{\substack{g'\in[t_-,t_+]\\ |m|\le M}}
 \Pr_{X\sim\mathcal N(0,g')}\{|X-m|\le r w(k)/2\}\right)^{2n_k}>0 .
\end{equation}
For a fixed target variance one may restrict the infimum to that variance. Section~\ref{sec:flows} gives examples where \eqref{eq:prod} follows from elementary Gaussian tails.

\paragraph{Endpoint budgets.}
Suppose $\Phi:\R^{2N}\to\R^{2N}$ is a $C^2$ symplectic diffeomorphism with inverse $\Psi$, and $y_*=\Phi(0)$ satisfies $\norm{y_*}_\infty\le B_0$. For $T=\Phi,\Psi$ put $P^T_{uv}=\sup_x|\partial_v T_u(x)|$ (the superscript labels a map, not a transpose). Each row and each column of $P^T$ has sum at most $L_0$, and each row and column of $(W_{uv}P^T_{uv})$ has sum at most $C_1$. For $Q_{a;uv}=\sup_x|\partial_u\partial_v\Psi_a(x)|$ suppose
\begin{equation}\label{eq:anch}
 \sup_a\sum_{u,v}Q_{a;uv}\le L_2,\qquad
 \sup_u\sum_{a,v}Q_{a;uv}\le L_2,\qquad
 \sup_u\sum_{a,v}W_{uv}Q_{a;uv}\le C_2.
\end{equation}
It is essential that in the last bound the fixed index is an \emph{input} to $\Psi$, and that all suprema over phase space precede the sums. These constants and $B_0$ are uniform over all sizes and maps under consideration.

\begin{theorem}[Uniform energy defect]\label{thm:gap}
Under the graph, weight and endpoint hypotheses above, suppose
\begin{equation}\label{eq:hetero}
 \Delta_N=2\left(N^{-1}\sum_i t_i^{-2}-g^{-2}\right)\ge\Delta_0>0.
\end{equation}
There is $\delta>0$, depending only on the stated budgets, the temperature interval, $\Delta_0$, $w$ and the shell envelope, such that
\[
 N^{-1}\E_\mu H_0(\Phi Z)\ \ge\ g+\delta,\qquad Z\sim\mu .
\]
No ordering or statistical law for the temperatures is required. The conclusion is uniform over inhomogeneous, size-dependent, nonlinear controls in the class.
\end{theorem}

\begin{corollary}[Positive temperature heterogeneity]\label{cor:variance}
A positive uniform lower bound on the variance of the numbers $\log t_i$ suffices in Theorem~\ref{thm:gap}. In particular the theorem applies to any arrangement of equal numbers of temperatures $a,b$, $a\ne b$, with $g=\sqrt{ab}$.
\end{corollary}
\begin{proof}
Use the uniform distribution on sites and put $Y=\log t_i-\log g$ and $W=\log(t_+/t_-)$. Then $|Y|\le W$, $\E Y=0$, and the second derivative of $e^{-2y}$ is at least $4e^{-2W}$ on this interval. Taylor's inequality gives $\Delta_N=2g^{-2}(\E e^{-2Y}-1)\ge4g^{-2}e^{-2W}\Var(\log t_i)$. With two equally frequent temperatures the left side is exactly $(a^{-1}-b^{-1})^2$. If all temperatures agree, the identity map attains the volume minimum.
\end{proof}

\section{From the symplectic invariant to local tests}\label{sec:proof}
We prove Theorem~\ref{thm:gap}. Let $A=\diag_i(t_i^{-1}I_2)$, $\alpha=t_-^{-1}$, $M(y)=D\Psi(y)$ and $S=M(y_*)$. Since the map preserves volume, $\rho$ is a positive density proportional to $\exp[-\Psi^TA\Psi/2]$. Its negative score and its derivative at the maximum are
\begin{equation}\label{eq:mode}
 b(y)=-\nabla\log\rho(y)=M(y)^T A\Psi(y),\qquad B=Db(y_*)=S^TAS .
\end{equation}

\subsection{Locating the defective entries}
Let $E=B-g^{-1}I$ and use the uniform constant $D_0=\alpha L_0^2+t_-^{-1}$. Symplecticity gives $JB=S^{-1}JAS$, whence
\[
 \Tr((JB)^2)=-2\sum_i t_i^{-2},\qquad
 \Tr((J/g)^2)=-2N/g^2 .
\]
Under a trace the difference of two squares equals the trace of the product of their difference and sum, even when the matrices do not commute. The row and column bounds give $\norm S_{2\to2}\le L_0$, so $\norm{JB+J/g}_{\Frob}\le\sqrt{2N}D_0$. Frobenius Cauchy--Schwarz yields
\[
 N\Delta_0\le\sqrt{2N}D_0\norm E_{\Frob},\qquad
 \norm E_{\Frob}^2\ge Nc_F,\quad c_F=\Delta_0^2/(2D_0^2).
\]
The two rows belonging to one site have total squared norm at most $U=2D_0^2$. Call a site defective if its row pair has squared norm at least $c_F/2$. If there are $k$ such sites then $Nc_F\le kU+(N-k)c_F/2\le kU+Nc_F/2$. Thus $k\ge fN$, with $f=c_F/(2U)$.

Using $W_{uv}\le W_{ua}W_{av}$, the weighted column and row bounds on $S$ give $\sum_v W_{uv}|B_{uv}|\le\alpha C_1^2$. Pick $R_0$ with $2\alpha^2 C_1^4/w(R_0)^2\le c_F/4$. At each defective site the squared contribution of columns outside radius $R_0$ is at most this quantity: bound the squared $\ell^2$ tail of each row by its squared $\ell^1$ tail. The diagonal part is inside the ball. The remaining norm squared is at least $c_F/4$ among at most $4V_{R_0}$ entries. Thus there are a root coordinate $u$ at the site and a scalar $v$ with
\begin{equation}\label{eq:entry}
 d(u,v)\le R_0,\qquad |E_{uv}|\ge\kappa:=\sqrt{c_F/(16V_{R_0})}.
\end{equation}

\subsection{Widening the test region}
Let $d_u(y)=b_u(y)-y_u/g$. For $\norm{y-y_*}_\infty\le s$ the maximum absolute row sum of $Db(y)-B$ is at most $C_Bs$, where $C_B=3\alpha L_0 L_2$. Indeed $\norm{\Psi(y)}_\infty\le L_0s$. The row and column sums of $|M(y)-S|$ are at most $L_2s$ by the first two bounds of \eqref{eq:anch}. In $M^TAM-S^TAS$ changing one factor at a time bounds the row sums by $2\alpha L_0L_2s$. The other Hessian term has $uv$ entry $\sum_a(\partial_u\partial_v\Psi_a)A_{aa}\Psi_a$. Its row sums are bounded by $\alpha L_0L_2s$ by the input-anchored bound.

Set $h=\min(1,\kappa/[2(1+C_B)])$ and $\epsilon=h\kappa/2$. On the segment $y_*\pm he_v$, the derivative $\partial_v d_u$ retains its sign with magnitude at least $\kappa/2$. The endpoint values differ by at least $h\kappa$, so at one endpoint $x_0$ the magnitude $|d_u(x_0)|$ is at least $\epsilon$. Importantly, $\norm{x_0}_\infty\le B_0+1$ and $\norm{\Psi(x_0)}_\infty\le L_0 h$.

For any vector $\xi$ with $|\xi_j|\le rW_{uj}$, we claim
\begin{equation}\label{eq:widen}
 |b_u(x_0+\xi)-b_u(x_0)|\le r A_w,\qquad
 A_w=\alpha(L_0h C_2+C_1^2).
\end{equation}
Write $y=x_0+\xi$ and $P_{au}=P^\Psi_{au}$. In the difference of the two products \eqref{eq:mode}, multiply the change in $M$ by $\Psi(x_0)$ and multiply the change in $\Psi$ by $M(y)$. The first contribution in absolute value is at most
\[
 \alpha L_0 h\,r\sum_{a,j}Q_{a;uj}W_{uj}\le\alpha L_0 h\,r C_2 .
\]
The second is bounded by
\begin{equation}\label{eq:kernel}
 \alpha r\sum_{a,j}P_{au}P_{aj}W_{uj}
 \le\alpha r\sum_a W_{ua}P_{au}\sum_j W_{aj}P_{aj}
 \le\alpha r C_1^2 .
\end{equation}
The line integrals used in these two estimates need not stay near the mode, which is why the majorants are global. Since $W_{uu}=1$, choose
\[
 r=\min\{1,\epsilon/[2(A_w+t_-^{-1})]\}.
\]
Then $d_u(x_0+\xi)$ has the sign of $d_u(x_0)$ and magnitude at least $\epsilon/2$ on the entire widening box. Widening the distant coordinates costs only the two weighted derivative sums; the width in coordinate $u$ is still $r$.

\subsection{Detecting a discrepancy in a finite marginal}
Let $B_L$ denote the coordinates of a ball of radius $L\ge R_0$ about the defective site. Freeze all coordinates outside the ball at their values in $y_*$, and set $c_u(y_{B_L})=b_u(y_{B_L},y_{*,B_L^c})$. Choose a smooth bump $0\le\chi\le1$ supported in $(-1,1)$, equal to one on $[-1/2,1/2]$, with $|\chi'|\le4$. Define
\[
 \phi=\sgn(d_u(x_0))\prod_{j\in B_L}
 \chi\!\left(\frac{y_j-x_{0,j}}{rW_{uj}}\right),
 \qquad F=c_u\phi-\partial_u\phi .
\]
Here $c_u$ is the full score evaluated on a frozen slice, \emph{not} the score of the marginal. Since $x_0-y_*$ is supported at $v\in B_L$, the frozen coordinates agree with $x_0$ outside the ball. On the support of $\phi$, \eqref{eq:widen} and $|b_u(x_0)|\le\alpha L_0^2h$ give
\[
 \norm F_\infty\le M_*:=\alpha L_0^2h+rA_w+4/r.
\]
Only one bump is differentiated. Integration by parts in the target marginal gives $\E_{\Ga}F=\E_{\Ga}[(c_u-y_u/g)\phi]$. This integrand is nonnegative and at least $\epsilon/2$ on the inner half of the box. By independence, the bound on the centers, and at most $2n_k$ coordinates in shell $k$,
\begin{equation}\label{eq:signal}
 \E_{\Ga}F\ge (\epsilon/2) P(r,B_0+1)=:\Lambda>0 .
\end{equation}
Every finite partial product is at least the infinite product in \eqref{eq:prod}, since all factors are at most one. Thus the right side is independent of $L$. The infinite product only bounds finite Gaussian probabilities. In particular no derivative of an infinite-volume density is needed. Figure~\ref{fig:box} shows the two coordinate widths and a finite example of the product.
\begin{figure}[htbp]\centering
\includegraphics[width=\linewidth]{figures/widening-box.pdf}
\caption{\textbf{Widening the coordinate windows.} A: Schematic sections of the product box, one representative scalar coordinate per shell. The full interval (pale) has half-width $r w(k)$; on the inner interval (dark), of half-width $r w(k)/2$, its bump factor is one. B: Finite log products for $g=2$, the worst center $|m|=1$ at that variance, $r=0.4$, $w(k)=(1+k)^{0.75}$ as in A, and square-lattice shells $n_0=1$, $n_k=4k$ for $k>0$. The plateau is a floating-point observation, not the proof of positivity.}\label{fig:box}
\end{figure}

To estimate the same test under $\rho$, let $Y=\Phi Z$, $\widetilde Y=(Y_{B_L},y_{*,B_L^c})$. Integrating the forward derivative from $0$ to $Z$ and using Minkowski gives $\norm{Y_j-y_{*,j}}_{L^2}\le\sum_k P^\Phi_{jk}\norm{Z_k}_{L^2}\le L_0\sqrt{t_+}$. In the following expansion the unmodified inverse is $\Psi(Y)=Z$:
\begin{align*}
 b_u(Y)-c_u(Y_{B_L})
 &=\sum_a [M_{au}(Y)-M_{au}(\widetilde Y)]A_{aa}Z_a\\
 &\quad+\sum_a M_{au}(\widetilde Y)A_{aa}[\Psi_a(Y)-\Psi_a(\widetilde Y)] .
\end{align*}
Bound the first change by $\sum_{j\notin B_L}Q_{a;uj}|Y_j-y_{*,j}|$. Cauchy--Schwarz bounds the mixed first moment with $|Z_a|$ by $L_0t_+$ without assuming independence. In the second sum use the majorant $P_{aj}$ on the changed inverse. Since $W_{uj}\ge w(L)$ outside, \eqref{eq:anch} and \eqref{eq:kernel} give
\begin{equation}\label{eq:freeze}
 \E_\rho|b_u(Y)-c_u(Y_{B_L})|
 \le C_{\rm tail}/w(L),\quad
 C_{\rm tail}=\alpha L_0\big(t_+ C_2+\sqrt{t_+}C_1^2\big).
\end{equation}
If the ball equals the graph, the error is zero. Integration by parts for the transported density gives $\E_\rho\partial_u\phi=\E_\rho b_u\phi$: integrate over the compact root coordinate support and then use Fubini. Integrability follows from $\Psi(Y)=Z$ and the column majorant for $M$. Hence $|\E_\rho F|\le C_{\rm tail}/w(L)$.

Now choose a single finite $L\ge R_0$ with $w(L)\ge2C_{\rm tail}/\Lambda$. The gap in test expectations is at least $\Lambda/2$. In the convention $\|\mu-\nu\|_{\rm TV}=\sup_A|\mu(A)-\nu(A)|$, it is at most $2M_*\|\rho_{B_L}-\gamma_{g,B_L}\|_{\rm TV}$. Pinsker's inequality now gives
\[
 \KL(\rho_{B_L}\Vert\gamma_{g,B_L})\ge\Lambda^2/(8M_*^2).
\]
On a square lattice an equal-width box pays a probability factor exponential in $-L^2$, while a fixed exponential derivative bound gives a freezing error only exponential in $-L$. Widening avoids having to compare those two rates.

\subsection{Adding the tests}
For any family of site sets $\mathcal B$ of multiplicity at most $m$, the product form of the target gives
\begin{equation}\label{eq:cover}
 \sum_{B'\in\mathcal B}\KL(\rho_{B'}\Vert\gamma_{g,B'})
 \le m\,\KL(\rho\Vert\Ga).
\end{equation}
To see the direction, order the sites. The block chain rule uses conditional laws given earlier sites \emph{in the block}. Such a law is a mixture of the conditionals given all earlier sites. Convexity of relative entropy in its first argument bounds each expected block term by the corresponding global term with the same one-site reference Gaussian. Every global term is nonnegative and is used at most $m$ times. This argument applies to continuous variables. The global entropy is finite here by \eqref{eq:kl} and the forward moment estimate.

Use \eqref{eq:cover} for the balls indexed by defective sites, counting repeated sets with their multiplicities (in particular when a ball fills the graph). By symmetry of distance their multiplicity is at most $V_L$, whether or not their sizes agree. Thus \eqref{eq:kl} proves Theorem~\ref{thm:gap} with, for instance,
\[
 \delta=\frac{t_- f\Lambda^2}{8 M_*^2 V_L}>0 .
\]
All its constants have been chosen before specifying the volume or the map. Positivity rather than the numerical size of this lower bound is the conclusion.

\section{Hamiltonian drives and admissible tails}\label{sec:flows}
We give sufficient conditions for the endpoint assumptions rather than imposing a particular graph or pulse protocol. Write $H(s,z)$ for the drive, measurable in $s$, $C^3$ in space for almost every $s$, on a time interval of length at most $T$. For readability a supremum over time below means an essential supremum. Suppose $\sup_{s,u}|\partial_uH(s,0)|\le F_0$ and set
\begin{align}
 K_w&=\sup_{s,u}\sum_v W_{uv}\sup_z|\partial_u\partial_vH(s,z)|,\nonumber\\
 Q_w&=\sup_{s,m}\sum_{\ell,n}W_{mn}\sup_z|\partial_\ell\partial_m\partial_n H(s,z)| .\label{eq:H}
\end{align}
Both are required to be uniformly finite.

\begin{proposition}\label{prop:flows}
The Hamiltonian flow for $X=J\nabla H$ satisfies the endpoint budgets with $C_1=L_0=e^{K_wT}$, $C_2=L_2=Q_wTe^{3K_wT}$ and $B_0=F_0Te^{K_wT}$.
\end{proposition}
\begin{proof}
The bounded Hessian and the force bound give global existence on the given time interval by the Lipschitz ODE estimate. The flow is symplectic because the fundamental matrix $U(s,t)$ satisfies $\partial_s(U^TJU)=0$ almost everywhere, and $U(t,t)=I$. Integrating the equation for $\Phi_s(0)$ in the sup norm gives the stated bound on $B_0$.

The matrix of entrywise suprema of $|DX(s,\cdot)|$ has weighted row and column sums at most $K_w$: the Hessian is symmetric and multiplication by $J$ permutes signed rows within a vertex. For nonnegative matrices, weighted absolute row and column sum bounds multiply under matrix multiplication, since $W_{uv}\le W_{um}W_{mv}$. In the iterated integral for the first variation, use positive majorants for $DX$ \emph{before} summing over paths; each ordered $j$-fold integral has weighted row and column sums at most $(K_w|s-t|)^j/j!$. This yields a trajectory-independent entrywise majorant of $U(s,t)$ with both sums at most $C_1$.

The $(a;v,j)$ entry of the second variation at time $T$ has the form
\[
 \int_0^T\sum_{\ell,m,n} U_{a\ell}(T,s)
 \,\partial_m\partial_n X_\ell(s,\Phi_s z)\,
 U_{mv}(s,0) U_{nj}(s,0)\,ds .
\]
Use the positive first-variation majorants and the entrywise suprema of $|D^2X|$. To fix the input $v$ and sum over $a,j$ with weight $W_{vj}$, use $W_{vj}\le W_{vm}W_{mn}W_{nj}$. Sum $a$ with the unweighted column bound on the first $U$ and $j$ with the weighted row bound on the last $U$. At fixed $m$, the sum over $\ell,n$ with $W_{mn}$ is at most $Q_w$. The last sum over $m$ uses the weighted column bound. The result is $TQ_w C_1^3$. For a fixed output sum first over the two inputs with unweighted row bounds, then over $m,n$ with the unweighted third-derivative bound at fixed $\ell$ (symmetry of $D^3 H$), and over $\ell$ with a row bound. This gives the same bound. Reverse time with Hamiltonian $-H(T-s,\cdot)$ to obtain the inverse estimates. The variation equations are integral equations under the stated time regularity. In particular no derivative of $H$ in time or fourth derivative in space was used.
\end{proof}

\begin{corollary}[Finite range on a graph]\label{cor:fr}
On a family of bounded-degree graphs suppose the unweighted versions of \eqref{eq:H} are bounded, and second and third derivatives vanish unless their participating sites have pairwise distances at most $R$, with $R$ fixed. With the other conditions of Proposition~\ref{prop:flows}, the energy gap holds for temperature arrays satisfying \eqref{eq:hetero}.
\end{corollary}
\begin{proof}
Use $w(k)=e^{\lambda k}$ for any fixed $\lambda>0$. The weighted derivative budgets cost at most a factor $e^{\lambda R}$. For example, uniform sums over incident local terms of support diameter $R$ of the suprema of their second and third derivative norms imply the unweighted bounds, up to factors depending on the size of an $R$-ball. For degree bounded by $D$ one can bound the shells by $\max(2,D)^k$. For fixed $r,M$ and large $k$ the complement of the interval in \eqref{eq:prod} has probability bounded by $2\exp[-c r^2 e^{2\lambda k}]$ uniformly in the center and variance, for $c>0$ depending on $t_+$. Multiplication by the shell count leaves a summable series. Every individual inner probability has a strictly positive infimum on the compact parameter set. Since $-\log(1-x)\le2x$ for small $x\ge0$, the product is positive. Now apply Proposition~\ref{prop:flows} and Theorem~\ref{thm:gap}.
\end{proof}

This includes the even alternating chain, all fixed-dimensional finite-range lattices, and bounded-degree graphs without a small boundary-to-volume ratio. Constants can depend on the degree.

\begin{corollary}[Power and logarithmic tails]\label{cor:power}
Suppose $n_k\le C(1+k)^{d-1}$ for fixed $d\ge1$. Consider
\[
 H(s,z)=\sum_i u_i(s,z_i)+\sum_{i<j}J_{ij}(s)v_{ij}(s,z_i,z_j),
\]
with uniformly bounded second and third derivatives of the site and pair potentials, and the stated force-at-zero and time bounds. Either of the following pointwise bounds on $|J_{ij}|$, writing $k=d(i,j)$, suffices for the gap under \eqref{eq:hetero}:
\[
 C(1+k)^{-\alpha'},\quad\alpha'>d,\qquad\text{or}\qquad
 C(1+k)^{-d}[\log(2+k)]^{-\beta},\quad\beta>3/2 .
\]
\end{corollary}
\begin{proof}
For the power law choose $w(k)=(1+k)^s$, $0<s<\alpha'-d$. Each pair contributes only a bounded number of scalar derivative terms per anchor. The moment $\sum_k n_k (1+k)^{s-\alpha'}$ is finite, which yields both budgets in \eqref{eq:H}. The Gaussian failure probability at large $k$ is bounded by $2\exp[-c r^2(1+k)^{2s}]$, summable against the shells. The weight is submultiplicative.

For the logarithmic case choose $1/2<s<\beta-1$ and $w(k)=[1+\log(1+k)]^s$. The weight is submultiplicative by $1+x+y\le(1+x)(1+y)$ for nonnegative $x,y$, applied both before and after the logarithm. The weighted shell sum is bounded in the tail by a constant times $\sum_{k\ge2}[k(\log k)^{\beta-s}]^{-1}$. The Gaussian error decays as $\exp[-c r^2(\log k)^{2s}]$ up to a constant factor. Since $2s>1$, it is summable against every fixed polynomial shell bound. In both cases the positive-product argument of Corollary~\ref{cor:fr} applies.
\end{proof}

\section{Accounting for thermal auxiliaries}\label{sec:aux}
\begin{corollary}\label{cor:aux}
Add $m\le cN$ initially independent auxiliary oscillators of temperature $g=\sqrt{ab}$ to $N$ engine oscillators with distinct balanced temperatures $a,b$. The joint initial state is a product. Impose the graph, center, weight and endpoint hypotheses on the \emph{whole} enlarged system with common budgets. Write $H_{\rm engine}$ for $H_0$ restricted to the engine sites. Let $H_C$ be the sum of the quadratic auxiliary energies and put $\Delta E_C=\E_{\rm final}H_C-mg$. There is $\delta_c>0$ uniform in $N,m$ and the drive such that
\[
 \E_{\rm final}H_{\rm engine}-Ng\ge (N+m)\delta_c-\Delta E_C.
\]
\end{corollary}
\begin{proof}
Adding any number of temperatures equal to $g$ does not change the geometric mean. It changes the mismatch per site to
\[
 \Delta_{N+m}=\frac{N}{N+m}(a^{-1}-b^{-1})^2
 \ge\frac{(a^{-1}-b^{-1})^2}{1+c}.
\]
Apply Theorem~\ref{thm:gap} to the joint system and subtract $\E_{\rm final}H_C$.
\end{proof}
Thus returning the \emph{mean auxiliary energy} suffices for a positive gap per engine site; exact return of the marginal is not required. Final correlations and non-Gaussian marginals are allowed. An auxiliary energy gain up to $\eta N$ costs up to $\eta$ in the lower bound per engine site. A growing density of auxiliaries, nonthermal inputs or discarded modes are not covered.

\section{Finite checks and limits of the bound}
The two-mode example gives a control for the signs and normalization. Cartesian Gaussian moments applied to the Poisson brackets give $-6250/6561$ again for $(m,n)=(2,1)$, and the bracket with $I_1+2I_2$ vanishes. At time $0.1$, tensor Gauss--Hermite quadrature of order $18$ along a fourth-order Runge--Kutta trajectory gives a pair energy of about $4.99524823$. At time one, orders $12$ and $18$ differ by about $0.0073$. The late-time quadrature is not used as a converged value or an optimum.

As a check of the tensor anchoring, consider the canonical shear $\Phi(q,p)=(q,p-\tau\nabla V(q))$, $V(q)=\sum_{i<j}c_{ij}\sin q_i\sin q_j$, on a $4\times4$ periodic square lattice with alternating temperatures four and one. For $\tau=0.2$ take $c_{ij}=0.04$ on nearest-neighbor edges and zero elsewhere, or $c_{ij}=0.04(1+d(i,j))^{-2.5}$ on all pairs. The respective weights are $e^{0.35k}$ and $(1+k)^{0.25}$. With root coordinate $q_1$, offset $h=0.15$ along $q_1$ and test radius $r=0.07$ (diagnostic choices, not the theorem constants), among 80 expanding-box samples the largest observed ratios of the root score change to \eqref{eq:widen} were $0.218$ and $0.237$ (rounded); the corresponding input-anchored Hessian ratios were $0.154$ and $0.117$. These examples test two specific maps, not all admissible controls. The shear is not asserted to extract work. Figure~\ref{fig:shear} compares these two diagnostics with the weighted first-derivative check.

The constants can be very small. For example, at variance $2$, center bound $1$, radius $r=0.4$, $w(k)=(1+k)^{0.75}$ and square-lattice shell sizes $4k$ ($k>0$), the log of the Gaussian inner-box product through shell $300$ is approximately $-1865.56$. This illustrates the cost of the witness, not the value of $\delta$. Analytic tail summability, not floating-point stabilization, proves positivity.

No power bound or optimal time--accuracy relation follows from this estimate. The regularity and centering assumptions are global, and the proof evaluates the score away from typical configurations. Generic potentials with unbounded curvature need not obey these assumptions. The power-law and logarithmic exponents are sufficient, not necessary. The result does not cover baths, unrestricted catalysts, arbitrary reference Hamiltonians, or control budgets growing with the system.

\begin{figure}[H]\centering
\includegraphics[width=\linewidth]{figures/shear-checks.pdf}
\caption{\textbf{Two finite shears compared with their analytic majorants.} Each point is the largest ratio across 80 widening-box samples for one map. From top to bottom the denominators are the root score-change bound $rA_w$, the input-anchored second-derivative bound $C_2$, and the weighted row/column first-derivative bound $C_1$. The dashed line marks one. These sample maxima do not certify global derivative bounds or an energy gap.}\label{fig:shear}
\end{figure}

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The research configurations requested GPT-6 Astra and GPT-6.1 Sol. Astra also assisted with preparing and reviewing the manuscript. The results are presented with written proofs. No human proof verification or formalization is claimed.


\small
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\raggedright
\bibitem{Qin} H.~Qin, E.~J. Kolmes, M.~Updike, N.~Bohlsen, and N.~J. Fisch,
Gromov ground state in phase space engineering for fusion energy,
\emph{Phys. Rev. E} \textbf{111}, 025205 (2025).
\href{https://doi.org/10.1103/PhysRevE.111.025205}{doi:10.1103/PhysRevE.111.025205}.
\bibitem{Updike} M.~Updike, N.~Bohlsen, H.~Qin, and N.~J. Fisch,
Minimizing phase-space energies, \emph{Phys. Rev. E} \textbf{112}, 035202 (2025).
\href{https://doi.org/10.1103/4rbz-cgxf}{doi:10.1103/4rbz-cgxf}.
\bibitem{Sackel} K.~Sackel, A.~Song, U.~Varolgunes, and J.~J. Zhu,
On certain quantifications of Gromov's nonsqueezing theorem,
\emph{Geom. Topol.} \textbf{28}, 1113--1152 (2024).
\href{https://doi.org/10.2140/gt.2024.28.1113}{doi:10.2140/gt.2024.28.1113}.
\bibitem{Campisi} M.~Campisi, Ergotropy of macroscopic classical systems, \emph{New J. Phys.} \textbf{28}, 124602 (2026).
\href{https://doi.org/10.1088/1367-2630/aec31f}{doi:10.1088/1367-2630/aec31f}.
\bibitem{Raz} H.~Raz and R.~Sims, Lieb--Robinson bounds for classical anharmonic lattice systems,
\emph{J. Stat. Phys.} \textbf{137}, 79--108 (2009).
\href{https://doi.org/10.1007/s10955-009-9839-5}{doi:10.1007/s10955-009-9839-5}.
\bibitem{Metivier} D.~M\'etivier, R.~Bachelard, and M.~Kastner, Spreading of perturbations in long-range interacting classical lattice models,
\emph{Phys. Rev. Lett.} \textbf{112}, 210601 (2014).
\href{https://doi.org/10.1103/PhysRevLett.112.210601}{doi:10.1103/PhysRevLett.112.210601}.
\bibitem{Gardner} C.~S. Gardner, Bound on the energy available from a plasma, \emph{Phys. Fluids} \textbf{6}, 839--840 (1963).
\href{https://doi.org/10.1063/1.1706823}{doi:10.1063/1.1706823}.
\bibitem{Li} S.-H. Li, C.-X. Dong, L.~Zhang, and L.~Wang, Neural canonical transformation with symplectic flows, \emph{Phys. Rev. X} \textbf{10}, 021020 (2020).
\href{https://doi.org/10.1103/PhysRevX.10.021020}{doi:10.1103/PhysRevX.10.021020}.
\bibitem{CR} J.-R. Chazottes and F.~Redig, Relative entropy, Gaussian concentration and uniqueness of equilibrium states, \emph{Entropy} \textbf{24}, 1513 (2022).
\href{https://doi.org/10.3390/e24111513}{doi:10.3390/e24111513}.
\bibitem{MT} M.~Madiman and P.~Tetali, Information inequalities for joint distributions, with interpretations and applications, \emph{IEEE Trans. Inf. Theory} \textbf{56}, 2699--2713 (2010).
\href{https://doi.org/10.1109/TIT.2010.2046253}{doi:10.1109/TIT.2010.2046253}.
\bibitem{Daniels} H.~A.~M. Dani\"els, Passivity and equilibrium for classical Hamiltonian systems, \emph{J. Math. Phys.} \textbf{22}, 843--846 (1981).
\href{https://doi.org/10.1063/1.524949}{doi:10.1063/1.524949}.
\bibitem{Chesi} G.~Chesi, C.~Macchiavello, and M.~F. Sacchi, Bosonic two-stroke heat engines with polynomial nonlinear coupling, \emph{Quantum Sci. Technol.} \textbf{10}, 035012 (2025).
\href{https://doi.org/10.1088/2058-9565/adcd98}{doi:10.1088/2058-9565/adcd98}.
\end{thebibliography}
\end{document}